\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[textwidth=6.05in,textheight=8.78in,centering,
            headheight=14pt,headsep=18pt,footskip=26pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{HTML}{135861}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true,
            pdfdisplaydoctitle=true]{hyperref}
\hypersetup{
  pdftitle={Gamma values and the ring of ordinary periods},
  pdfauthor={Mark Stander},
  pdfsubject={Conditional results on Gamma values, the reciprocal of pi and ordinary periods},
  pdfkeywords={Gamma function, Kontsevich-Zagier periods, Fermat curves, Hodge-Tate comparison}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{orbit}{Period-orbit hypothesis (O)}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Per}{\mathcal P}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\Bet}{\mathrm{B}}
\DeclareMathOperator{\den}{den}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\gr}{gr}
\newcommand{\paper}[2]{\href{#1}{\emph{#2}}}
\newcommand{\alg}[1]{{#1}^{\mathrm{alg}}}
\newcommand{\fpart}[1]{\{#1\}}
\newcommand{\vv}{\mathbf v}
\newcommand{\ttt}{\mathbf t}
\newcommand{\zz}{\mathbf z}
\newcommand{\one}{\mathbf 1}
\newcommand{\Lat}{\Lambda}
\newcommand{\mon}{\mathcal M}
\DeclareMathOperator{\Span}{span}
\begin{document}
\title[Gamma values and ordinary periods]
      {Gamma values and the ring of ordinary periods}
\author{Mark Stander}
\email{\href{mailto:mark.stander@gmail.com}{mark.stander@gmail.com}}
\date{13 December 2026}

\begin{abstract}
Let \(\Per\) be the ring of ordinary Kontsevich--Zagier periods and
\(F\) its fraction field. Assuming the period-orbit assertion of OpenAI
for finite sums of cohomology groups, we compute the degree over \(F\)
of every product of integer powers of Gamma values at rational arguments.
We also show that the only ordinary periods algebraic over
\(\overline{\Q}(\pi)\) are polynomials in \(\pi\) with algebraic
coefficients. In particular \(1/\pi\) is not an ordinary period.
The appendix extends the degree formula to rational powers and
describes all ordinary periods algebraic over fields of rational Gamma values.
\end{abstract}
\maketitle

\section{Two questions about the Gamma function}\label{sec:statement}

Euler's integral gives \(\Gamma(1/2)^2=\pi\). What happens on taking a
square root or a reciprocal of this period? Both \(\sqrt{\pi}\) and
\(1/\pi\) have long been candidates for numbers outside the ring of
periods \cite{Wald}. They lead to different questions. A square root may
lie outside the fraction field, whereas the reciprocal of a nonzero
period always belongs to that field.

Let \(k=\overline{\Q}\subset\C\). Write \(\Per\) for the ring of complex
numbers whose real and imaginary parts are absolutely convergent
integrals of rational functions over semialgebraic domains, with rational
data. We call these \emph{ordinary} or \emph{effective} periods. In
particular \(k\subset\Per\). We use this ring before inverting \(2\pi i\).
Put \(F=\Frac(\Per)\) and write \(\alg{K}\) for the algebraic closure
of \(K\) inside \(\C\).

Both theorems below assume the period-orbit hypothesis \textup{(O)}
in Section~\ref{sec:orbit}. We state this input explicitly and do not
prove it here.

\begin{theorem}[Gamma degrees]\label{thm:degree}
For \(r_i\in\Q\setminus\Z_{\leq0}\) and \(m_i\in\Z\), let
\(M=\prod_{i=1}^{\ell}\Gamma(r_i)^{m_i}\). Then
\begin{equation}\label{eq:main}
      [F(M):F]=\den\!\left(\sum_{i=1}^{\ell}m_i r_i\right),
\end{equation}
where \(\den\) is the positive reduced denominator, equal to one
on integers. In particular \(\Gamma(a/N)\) has degree \(N\) over
\(F\) for \(0<a<N\) and \(\gcd(a,N)=1\).
\end{theorem}

\begin{theorem}[Periods algebraic over \(\pi\)]\label{thm:pi}
One has
\begin{equation}\label{eq:piclass}
   F\cap\alg{k(\pi)}=k(\pi), \qquad
   \Per\cap\alg{k(\pi)}=k[\pi].
\end{equation}
In particular, \(\sqrt{\pi}\notin F\) and \(1/\pi\in F\setminus\Per\).
\end{theorem}

The common ingredient is a substitution sending \(\pi\) to \(\pi t\).
Fractions of periods become rational functions of \(t\). Ordinary
periods become polynomials. This last assertion is the crucial step
for the reciprocal and is proved in Section~\ref{sec:pi}. In the appendix
we replace \(k(\pi)\) by fields of Gamma values. The resulting rings
already have nontrivial defining relations at denominator five.
\newpage
\section{A valuation on the field of periods}\label{sec:orbit}

Consider a finite direct sum of cohomology groups of smooth
quasi-projective varieties over a number field \(K\subset k\), including
a Tate summand \(\Q(-1)\). In algebraic de Rham and rational Betti bases,
let \(P\) be the matrix of the comparison
\[
       H_{\dR}\otimes_K\C \longrightarrow H_{\Bet}\otimes_{\Q}\C .
\]
Its entries are integrals, and the Tate entry is \(2\pi i\). Use the
integral Betti lattices modulo torsion and Betti--\'etale comparison to
express the \(2\)-adic Galois action in Betti coordinates. We use the
following special case of the orbit assertion in
\cite[Theorem~7.3 and \S8.1]{OAI}, as formulated in
\cite[\S3.1, P1]{GoMT}. In that notation \(P=c^{-1}\).

\begin{orbit}
For every such direct sum, the identity component of the Zariski closure
of the \(2\)-adic Galois image descends in Betti coordinates to a group
\(G\) over \(\Q\). For every polynomial \(R\) over \(k\) in the matrix
entries,
\begin{equation}\label{eq:orbit}
         R(P)=0 \quad\Longrightarrow\quad
         R(gP)=0 \qquad \text{for all }g\in G(\C).
\end{equation}
\end{orbit}

We use \textup{(O)} throughout, including in the appendix. The scope of
\eqref{eq:orbit} matters. To test whether a specific number is a period,
we must allow a proposed integral coming from an unrelated variety in
the same direct sum.

These matrices generate \(F\) over \(k\). Indeed, \(\Per\) is spanned over
\(k\) by comparison entries of \(H^h(X,D)\), with \(X\) smooth and
quasi-projective and \(D\) a simple normal crossings divisor
\cite[Ch.~11]{HMS}. The construction in \cite[Lemma~4.1]{LLN} realizes
such a group, up to Tate twist, as a direct summand of absolute
cohomology of a smooth variety. In adapted bases the comparison of a
summand is a diagonal block. Twists contribute powers of \(2\pi i\),
invertible in \(F\). Conversely, absolute cohomology entries are
ordinary periods. All data in a finite list descend to a number field.

\begin{lemma}\label{lem:v}
Under \textup{(O)} there is a \(k\)-embedding
\(\Phi:F\hookrightarrow\C(t)\) with \(\Phi(x)|_{t=1}=x\) for all \(x\in F\)
and \(\Phi(2\pi i)=2\pi i\,t\). In particular,
\(v(x)=\ord_{t=0}\Phi(x)\) is a discrete valuation on \(F\) with
\(v(\pi)=1\).
\end{lemma}

\begin{proof}
Fix embeddings \(\iota:k\hookrightarrow\C_2\) and
\(\jmath:\C_2\hookrightarrow\C\) with \(\jmath\iota=\mathrm{id}_k\).
The second is an abstract field embedding, obtained by choosing
transcendence bases. At the place determined by \(\iota\) the
representation is de Rham by \cite[Theorem~3.6]{Bei}. Its Hodge--Tate
grading defines a cocharacter acting by \(t^q\) on the summand
corresponding to \(\gr^q H_{\dR}\), with exponent \(1\) on \(\Q_2(-1)\).

This cocharacter lies in \(G_{\C_2}\). Indeed, by Chevalley's theorem the
full algebraic monodromy group is the stabilizer of a line in a tensor
construction on the representation and its dual, allowing sums and
subquotients. The line is stable under the local Galois group. Functoriality
and tensor compatibility of the Hodge--Tate grading therefore preserve
the line. The cocharacter has connected image containing the identity.

Transport by \(\jmath\) gives \(\mu:\Gm\to G_{\C}\). For a rational
function \(f\) over \(k\) defined at \(P\), set
\[
                   \Phi\bigl(f(P)\bigr)=f\bigl(\mu(t)P\bigr).
\]
The grading respects direct sums and restriction to finite extensions
of \(K\). Thus two expressions for the same element of \(F\) can be
compared in a single system with the same substitution on each original
block. After clearing denominators, \eqref{eq:orbit} gives equality as
rational functions of \(t\). Every denominator used is nonzero at \(1\),
so evaluation there recovers the original element and proves injectivity.
The Tate summand gives the stated normalization.
\end{proof}

\newpage
\section{Why the reciprocal of \texorpdfstring{\(\pi\)}{pi} is excluded}\label{sec:pi}

\begin{lemma}\label{lem:poly}
The substitution in Lemma~\ref{lem:v} satisfies
\(\Phi(\Per)\subseteq\C[t]\).
\end{lemma}

\begin{proof}
We check that undoing the Tate twists used in Section~\ref{sec:orbit}
creates no negative exponents on the relative groups. Write
\(D=\bigcup_{i=1}^b D_i\), and let \(s_i\) be the canonical section of
\(\mathcal O_X(D_i)\). The construction of \cite[Lemma~4.1]{LLN} uses the
smooth variety \(Z\) over \(X\) defined by \(u_i v_i=s_i\), with \(u_i\)
scalar and \(v_i\) in that line bundle. The retractions \(\tau_i\)
replace the \(i\)-th pair by \((1,s_i)\). For the rational projector
\(\epsilon=\prod_i(1-\tau_i^*)\), that construction gives
\[
         \epsilon H^{h+b}(Z)\simeq H^h(X,D)(-b).
\]
Here is the comparison in more detail. Write \(Z_D\) for the inverse
image of \(D\), and \(Z^\circ\) for the locus \(\prod u_i\ne0\).
On each intersection of the inverse images of components of \(D\),
some equation becomes \(u_iv_i=0\). Contracting this pair to zero and
then moving it to \((1,0)\) gives a homotopy to \(\tau_i\).
The closed-cover spectral sequence and idempotence show that \(\epsilon\)
kills \(H^*(Z_D)\). Thus we can pass to \(H^*(Z,Z_D)\).

Restriction to \(Z^\circ\) preserves this relative cohomology. Indeed,
near a point of \(D\), use the vanishing \(s_i\) as part of a local
coordinate system after trivializing the bundles. Scale those coordinates
by \(\lambda^2\), with \(\lambda\) going from one to zero. Scale their
pairs by \((\lambda u_i,\lambda v_i)\) on \(Z\) and by
\((u_i,\lambda^2 v_i)\) on \(Z^\circ\). Both local pairs deform into
their boundaries, so their relative direct images agree on stalks.
Off \(D\) restriction is an isomorphism. The open pair is
\((X,D)\times\Gm^b\), on which \(\epsilon\) selects \(H^1\) in each
torus factor. The resulting comparison uses algebraic maps of pairs
and exterior products, hence respects the Hodge filtration.

Every Hodge index of \(H^h(X,D)\) is nonnegative. For a smooth variety
this follows from the logarithmic de Rham complex in degrees
\(\geq0\). Apply the same bound to the smooth intersections of the
\(D_i\), then use the closed-cover spectral sequence and the exact
sequence of the pair, with strictness of the Hodge filtration.
The grading on \(\epsilon H^{h+b}(Z)\) therefore has exponents at least
\(b\), by filtered de Rham comparison. Dividing the comparison entries
by \((2\pi i)^b\) subtracts \(b\) from those exponents under \(\Phi\).
The resulting matrices have polynomial entries. The spanning statement
of Section~\ref{sec:orbit} gives the claim.
\end{proof}

\subsection*{A direct test for the reciprocal}
If \(1/\pi\in\Per\), Lemma~\ref{lem:poly} gives a polynomial
\(f(t)=\Phi(1/\pi)\). Applying \(\Phi\) to \(\pi\cdot(1/\pi)=1\) gives
\[
                         \pi t f(t)=1 .
\]
This is a polynomial identity. Evaluation at \(t=0\) gives \(0=1\).
This does not require a group element at zero.
The identity on \(t\ne0\) extends to zero by polynomiality.

In Gamma notation this rules out \(\Gamma(1/2)^{-2}\), even though
its inverse is the ordinary beta period
\[
       \Gamma(1/2)^2=B(1/2,1/2)
               =\int_0^1\frac{du}{\sqrt{u(1-u)}}=\pi .
\]
In the same way, \((1+\pi t)f(t)=1\) fails at \(t=-1/\pi\).
Thus \(1/(1+\pi)\) is excluded as well.

\begin{proof}[Proof of Theorem~\ref{thm:pi}]
Set \(T=\pi t\). If \(x\in F\) is algebraic over \(k(\pi)\), then
\(\Phi(x)\in\C(T)\) is algebraic over \(k(T)\). The latter field is
relatively algebraically closed in \(\C(T)\). Indeed an irreducible
polynomial over \(k(T)\), made primitive over \(k[T]\), stays irreducible
over \(\C[T]\) since \(k\) is algebraically closed. Thus
\(\Phi(x)\in k(T)\). If \(x\in\Per\), Lemma~\ref{lem:poly} gives
\(\Phi(x)\in k(T)\cap\C[T]=k[T]\). Specialize at \(t=1\) for the two
inclusions. The reverse inclusions follow from \(\pi\in\Per\).
Finally \(T\) has odd order at zero, so has no square root in \(k(T)\).
\end{proof}
\newpage
\section{Fermat integrals and the norm argument}\label{sec:proof}

For \(N\geq 2\) put \(\gamma_N=\Gamma(1/N)\) and
\[
 b_j=B(j/N,1/N)=\int_0^1 u^{j/N-1}(1-u)^{1/N-1}\,du
                    \qquad(1\leq j<N).
\]
Euler's beta identity gives \(b_j=\Gamma(j/N)\gamma_N/\Gamma((j+1)/N)\).
Telescoping and using \(\Gamma(1)=1\) yields
\begin{equation}\label{eq:tel}
 c_N:=\prod_{j=1}^{N-1}b_j=\gamma_N^N,\qquad
 \Gamma(a/N)=\frac{\gamma_N^a}{\prod_{j=1}^{a-1}b_j}
                  \quad(1\leq a\leq N).
\end{equation}

\begin{lemma}\label{lem:beta}
Each \(b_j\) is a nonzero ordinary period, and the embedding constructed in
Lemma~\ref{lem:v} satisfies \(\Phi(b_j)=t b_j\). In particular,
\(v(c_N)=N-1\).
\end{lemma}

\begin{proof}
The reflection formula gives \(b_{N-1}=\pi/\sin(\pi/N)\), so the
assertion follows from the Tate summand in this case. This covers \(N=2\).

For \(1\leq j\leq N-2\), take the smooth projective Fermat curve with
affine equation \(x^N+y^N=1\). Let \(\delta\) be the real arc in the first
quadrant from \((0,1)\) to \((1,0)\). Write \(\sigma_x,\sigma_y\) for
multiplication of the respective coordinate by
\(\xi=\exp(2\pi i/N)\). Each endpoint is fixed by one of these maps, so
\(\Delta=(1-\sigma_x)(1-\sigma_y)\delta\) is a cycle. Substitution of
\(u=x^N\) on \(\delta\) gives the classical period formula \cite{Roh}
\begin{equation}\label{eq:fermat}
  \int_\Delta x^{j-1}y^{1-N}\,dx
            = (1-\xi^j)(1-\xi)\,\frac{b_j}{N}.
\end{equation}
The coefficient of \(b_j\) is nonzero and algebraic.

The differentials \(x^{a-1}y^{b-N}\,dx\), for \(a,b\geq1\) and
\(a+b<N\), form a basis of holomorphic differentials. Indeed, the curve
equation gives regularity at \(y=0\), the order at infinity is
\(N-a-b-1\), and the distinct characters \((\xi^a,\xi^b)\) number
\((N-1)(N-2)/2\), the genus. Their conjugates supply the remaining
characters in \(H^1\). Thus the \((\xi^j,\xi)\)-eigenspace is a line
of Hodge index one.

Enlarge \(K\) to contain \(\xi\). Both comparisons respect the two
automorphisms, and \(\jmath\iota\) fixes their eigenvalues. Hence the
cocharacter of Lemma~\ref{lem:v} acts by \(t\) on this same Betti line.
The comparison image of the differential in \eqref{eq:fermat} lies on
the line, so its pairing with \(\Delta\) is multiplied by \(t\).
Multiplying over \(j\) gives the valuation of \(c_N\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
Write \(L_N=F(\gamma_N)\) and \(d=[L_N:F]\). By \eqref{eq:tel} we have
\(d\leq N\). The element \(z=\mathrm{N}_{L_N/F}(\gamma_N)\in F^\times\)
satisfies
\[
     z^N=\mathrm{N}_{L_N/F}(c_N)=c_N^d,\qquad
     N v(z)=d(N-1).
\]
As \(v(z)\in\Z\) and \(\gcd(N,N-1)=1\), we have \(N\mid d\), hence
\(d=N\). This uses the valuation only on elements of \(F\).

Consequently \(X^N-c_N\) is irreducible over \(F\). Since \(F\) contains
\(\xi=e^{2\pi i/N}\), the extension \(L_N/F\) is cyclic with generator
\(\gamma_N\mapsto\xi\gamma_N\).

Take \(N\geq2\) to be any common
denominator of the \(r_i\). Choose \(1\leq a_i\leq N\) with
\(r_i\equiv a_i/N\pmod{\Z}\). By the recurrence for \(\Gamma\) and
\eqref{eq:tel}, \(M=u\gamma_N^s\) with \(u\in F^\times\) and
\(s=\sum_i m_i a_i\). Its orbit therefore has size
\[
  \frac{N}{\gcd(N,s)}=\den(s/N)=\den\!\left(\sum_i m_i r_i\right).
  \qedhere
\]
\end{proof}

\newpage
\section{Joint degrees and worked examples}\label{sec:examples}

Set \(L_1=F\). Each \(L_N\) contains all Gamma values at rational
arguments with denominator dividing \(N\), away from the poles.

\begin{corollary}\label{cor:joint}
Assume \textup{(O)}. For monomials \(M_1,\ldots,M_h\) as in
Theorem~\ref{thm:degree}, let \(D\) be the least common multiple of their
individual degrees over \(F\). Then
\[
       F(M_1,\ldots,M_h)=L_D,\qquad [L_D:F]=D.
\]
The field generated over \(F\) by all Gamma values at rational arguments
away from the poles is Galois with group \(\widehat{\Z}\).
\end{corollary}

\begin{proof}
Choose a common denominator \(N\) for every argument. If \(d\mid N\),
formula \eqref{eq:tel} gives \(\gamma_d\in F^\times\gamma_N^{N/d}\),
where \(\gamma_1=1\). Hence \(L_d\) is the unique subfield of \(L_N\)
of degree \(d\) over \(F\). Their composita correspond to least common
multiples, proving the first claim. The generators
\(\gamma_N\mapsto e^{2\pi i/N}\gamma_N\) restrict to the corresponding
generators for \(d\mid N\). Taking the inverse limit gives
\(\varprojlim_N\Z/N\Z=\widehat{\Z}\).
\end{proof}

For example, \(\Gamma(1/3)\) and \(\Gamma(1/4)\) together generate
\(L_{12}\). Their quotient has degree twelve, so it generates this
same field on its own.

If the right side of \eqref{eq:main} is \(d\), the theorem applied to
\(M^d\) gives \(M^d\in F\). Thus \(X^d-M^d\) is the minimal polynomial
of \(M\) over \(F\). The degree alone does not decide membership in
\(\Per\), even for \(d=1\).

The cyclic action also describes linear relations over \(F\). Group a
sum of monomials by the class of \(\sum_i m_i r_i\) in \(\Q/\Z\).
For a common denominator \(N\), distinct classes give distinct elements
of the basis \(1,\gamma_N,\ldots,\gamma_N^{N-1}\) up to factors in
\(F^\times\). The sum vanishes exactly when each group sums to zero.

\subsection*{Worked examples}
Write \(A=B(1/3,1/3)\). The relation
\(\Gamma(1/3)^3=(2\pi/\sqrt{3})A\) follows from \eqref{eq:tel}.
The table distinguishes membership in the ring from membership in the
field. All conclusions use \textup{(O)}.

\begin{center}
\renewcommand{\arraystretch}{1.29}
\begin{tabular}{@{}lcll@{}}
\toprule
Number \(x\) & \([F(x):F]\) & \(x\in\Per\) & Reason\\
\midrule
\(\Gamma(1/2)^2\) & 1 & Yes & \(\pi\), the area of a disk\\
\(\Gamma(1/2)^{-2}\) & 1 & No & \(1/\pi\) gives a pole at \(t=0\)\\
\(1/(1+\pi)\) & 1 & No & Pole at \(t=-1/\pi\)\\
\(\sqrt{1+\pi}\) & 2 & No & \(1+T\) has a simple zero\\
\(\Gamma(1/3)^3\) & 1 & Yes & Product of two beta values\\
\(\Gamma(1/3)/\Gamma(1/4)\) & 12 & No & \(1/3-1/4=1/12\)\\
\(\Gamma(1/3)^3/\pi^2\) & 1 & No & Conjugate order, Appendix~\ref{app:orders}\\
\bottomrule
\end{tabular}
\end{center}

The third row shows why polynomiality is stronger than a test at zero
alone. The last row has a different obstruction. Its image under
\(\Phi\) is a constant because \(\Phi(A)=tA\). To detect a pole we must
use another embedding of the cyclotomic field. The appendix develops
this test and proves its converse.

A uniform consequence of Theorem~\ref{thm:pi} is that a reduced fraction
\(a(\pi)/b(\pi)\), with \(a,b\in k[X]\) coprime and \(b\ne0\), is an
ordinary period exactly when \(b\) is constant. In particular, every
negative integral power of \(\pi\) lies in \(F\setminus\Per\).

\newpage
\appendix
\section{Rational powers and conjugate orders}\label{app:orders}

Fix \(N\geq2\), set \(U=(\Z/N\Z)^\times\), and write \(\{x\}\) for
the fractional part of \(x\). Let \(\mon_N\) consist of products
\(M=c_0\prod_i\Gamma(r_i)^{m_i}\) with \(c_0\in k^\times\),
\(Nr_i\in\Z\), no poles, and \(m_i\in\Q\). All choices of roots are allowed. Changing a choice
multiplies \(M\) by an element of \(k^\times\). For \(u\in U\) define
\[
 h_u(r)=\fpart{-ur},\qquad
 \vv(M)_u=\sum_i m_i h_u(r_i),\qquad
 e_j=h(j/N)+h(1/N)-h((j+1)/N).
\]
Here \(h(r)=(h_u(r))_{u\in U}\). The order vector \(\vv(M)\) will be
shown to depend only on the number \(M\).

\begin{theorem}\label{thm:powers}
Under \textup{(O)}, for \(M\in\mon_N\),
\begin{align}
 [F(M):F]&=\min\{d\geq1:\ d\in\Z,\ d\vv(M)\in\Z^U\},\label{eq:fracdeg}\\
 M\in\Per&\quad\Longleftrightarrow\quad \vv(M)\in\Z_{\geq0}^U.
 \label{eq:effective}
\end{align}
\end{theorem}

\begin{proof}[Proof of necessity and the degree lower bound]
For each \(u\), conjugate the coefficients of the Betti matrix of \(\mu\)
by an automorphism of \(\C\) sending \(\xi\) to \(\xi^{u^{-1}}\).
Here \(\xi=e^{2\pi i/N}\). The resulting \(\mu_u\) lies in \(G_\C\)
by rational descent. Only the cocharacter is conjugated. The coefficients
of identities and the comparison matrix \(P\) stay fixed.

The Fermat automorphisms act by rational matrices on Betti cohomology.
Thus the exponent of \(\mu_u\) on the \((\xi^j,\xi)\)-line is the
exponent of \(\mu\) on the \((\xi^{uj},\xi^u)\)-line. For \(j<N-1\)
this is one if the least positive residues of \(uj,u\) sum to less than
\(N\), and zero otherwise. This equals \(e_{j,u}\). For \(j=N-1\),
\(e_{j,u}=1\) by the Tate calculation.

In \eqref{eq:orbit} use \(\prod_{u\in U}\mu_u(t_u)\) in a fixed order
with independent variables. Lemmas~\ref{lem:v} and~\ref{lem:poly}
give a substitution \(\Psi:F\hookrightarrow\C(\ttt)\) satisfying
\begin{equation}\label{eq:psi}
 \Psi(\Per)\subseteq\C[\ttt],\quad \Psi(x)(\one)=x,\quad
 \Psi(b_j)=b_j\ttt^{e_j},\qquad \ttt^w=\prod_u t_u^{w_u}.
\end{equation}
Indeed each factor acts polynomially on effective blocks, which have
rational Betti bases. Commutativity on other blocks is unnecessary.

Clear the exponents and then use \eqref{eq:tel}. The corresponding
identities for vectors are
\(h(a/N)=a h(1/N)-\sum_{j<a}e_j\) and
\(Nh(1/N)=\sum_{j<N}e_j\). Thus for some integer \(q\geq1\),
\(c\in k^\times\) and \(a_j\in\Z\),
\[
  M^q=c\prod_j b_j^{a_j},\qquad q\vv(M)=\sum_j a_j e_j.
\]
Consequently \(\Psi(M^q)=M^q\ttt^{q\vv(M)}\).
Comparing common powers proves that the vector is intrinsic.
If \(M\in\Per\), the orders of \(\Psi(M)\) along \(t_u=0\) are
nonnegative integers. For \(m=[F(M):F]\) and
\(z=\mathrm{N}_{F(M)/F}(M)\), the identity \(z^q=(M^q)^m\) similarly
gives \(m\vv(M)\in\Z^U\). Thus the minimum in \eqref{eq:fracdeg}
divides \(m\).
\end{proof}

\subsection*{A pole visible only after conjugation}
At \(N=3\), with \(u=1,2\) in that order, the vector of
\(\Gamma(1/3)\) is \((2/3,1/3)\) and that of \(\pi\) is \((1,1)\).
Consequently
\[
  \vv\bigl(\Gamma(1/3)^3/\pi^2\bigr)
      =3(2/3,1/3)-2(1,1)=(0,-1).
\]
The first substitution gives a constant. The second produces a pole,
which excludes this quotient from \(\Per\).

\newpage
\section{Realization of integral orders by CM periods}\label{app:cm}

The integral vectors that occur have a symmetry. Put
\[
 \Lat=\{w\in\Z^U:w_u+w_{-u}\text{ is independent of }u\},\qquad
 \Lat_+=\Lat\cap\Z_{\geq0}^U .
\]
Every \(\vv(M)\) has constant pair sum because \(h_u(r)+h_{-u}(r)\)
is one for nonintegral \(r\) and zero otherwise. The converse in
Theorem~\ref{thm:powers} uses complex multiplication (CM).

\begin{lemma}\label{lem:cm}
There is a homomorphism \(p:\Lat\to\C^\times/k^\times\) with
\(p(e_j)=[b_j]\). Each class \(p(w)\) has representatives in \(F\),
and in \(\Per\) when \(w\in\Lat_+\).
\end{lemma}

\begin{proof}
For \(N=2\) use \(p(w)=[\pi]^{w_1}\). Suppose \(N>2\) and put
\(E=\Q(\xi)\). Give the rational vector space \(E\) the Hodge structure
\(W(w)\) with type \((w_u,w_{-u})\) at the embedding
\(\xi\mapsto\xi^u\). Its weight is the common pair sum \(s\).

For \(w\geq0\) realize \(W(w)\) in the cohomology of a product of CM
abelian varieties, as in \cite[Theorem~3]{Ab}. Explicitly, form \(s\)
CM types by choosing, in each pair \(u,-u\), the embedding \(u\)
in exactly \(w_u\) of the types. Each type is realized in \(H^1\)
of a CM abelian variety over \(k\) \cite{Mil}. Tensor over \(E\), retaining the
summands with matching embeddings. This is a rational direct summand
by separability of \(E\), and its Hodge types are as required. For
\(s=0\) take copies of \(\Q(0)\). For general \(w\), first add a large
multiple of \(\one\), then undo the Tate twist.

Define \(p(w)\) as the comparison scalar on the identity embedding
line, modulo \(k^\times\), in algebraic de Rham and \(k\)-Betti bases.
This definition is independent of the realization. Indeed, the
projectors and the \(E\)-linear Hodge isomorphisms between realizations
are Hodge tensors on products of abelian varieties with Tate twists.
By Deligne's theorem \cite[Theorem~2.11]{Del} they are absolute Hodge.
Their de Rham coordinates are in \(k\). To see this, every conjugate
under \(\operatorname{Aut}(\C/k)\) has rational Betti coordinates on the
same variety. The orbit is countable, whereas a transcendental
coordinate has uncountably many conjugates. Thus the comparison scalar
changes only by an algebraic factor. Tensoring over \(E\) gives
\(p(w+w')=p(w)p(w')\), and the construction gives the stated
representatives.

For \(j<N-1\) take the sum of the \((\xi^{uj},\xi^u)\)-lines of the Fermat
curve over \(u\in U\). The sum of their character projectors is rational.
With \(\xi\) acting by \(\sigma_y^*\), this is \(W(e_j)\), by the
calculation in Appendix~\ref{app:orders}. Its \(H^1\) realization is
available on the Jacobian. Formula \eqref{eq:fermat} gives
\(p(e_j)=[b_j]\). The last factor uses \(E\otimes\Q(-1)\).
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:powers}]
If \(w=\vv(M)\) is integral then \([M]^q=p(w)^q\) by the factorization
in Appendix~\ref{app:orders}. The group \(\C^\times/k^\times\) is
torsion-free since \(k\) is algebraically closed. Hence \([M]=p(w)\).
This proves the sufficient condition
in \eqref{eq:effective}. For the minimum \(d\) in \eqref{eq:fracdeg}
apply the same argument to \(M^d\) to get \(M^d\in F\), as required.
\end{proof}

\subsection*{A fractional exponent}
Let \(A=B(1/3,1/3)\). Since \(\vv(A)=(1,0)\), every choice of
\(\sqrt A\) has degree two over \(F\). More generally
\(A^{a/b}\) has degree \(b\) for \(a/b\) in lowest terms with \(b>0\).
This example distinguishes the integral- and rational-exponent formulas.
Writing \(\sqrt A=\Gamma(1/3)\Gamma(2/3)^{-1/2}\) gives the weighted
argument sum zero, so extending \eqref{eq:main} unchanged to rational
powers would incorrectly predict degree one.

\newpage
\section{All ordinary periods algebraic over Gamma values}\label{app:class}

Let \(K_N=k(\Gamma(a/N):1\leq a<N)\). We now allow numbers algebraic
over \(K_N\) with no prescribed expression in Gamma values.

\begin{theorem}\label{thm:class}
Under \textup{(O)}, for every \(N\geq2\),
\begin{align}
 F\cap\alg{K_N}
     &=k\bigl(M\in\mon_N:\vv(M)\in\Lat\bigr),\label{eq:field}\\
 \Per\cap\alg{K_N}
     &=\Span_k\{M\in\mon_N:\vv(M)\in\Lat_+\}.\label{eq:ring}
\end{align}
The field in \eqref{eq:field} is purely transcendental over \(k\).
Its transcendence degree is \(1\) for \(N=2\) and
\(1+\varphi(N)/2\) for \(N>2\), where \(\varphi\) is Euler's totient.
\end{theorem}

\begin{proof}
We include the rank calculation of \cite[\S9.2]{LLS} to identify
the ambient lattice. The rational span of the \(e_j\) is \(\Lat_\Q
=\Lat\otimes_\Z\Q\). By telescoping, this span equals that of the
\(h(a/N)\), since \(\sum_j e_j=Nh(1/N)\). It contains
\(e_{N-1}=\one\), which suffices for \(N=2\). For \(N>2\) the space
\(\Lat_\Q\) is the direct sum of the constants and the odd functions
on \(U\). The span is stable under translations by \(U\). Every odd
character of \(U\) is induced by a primitive odd character \(\chi\)
of some conductor \(f\mid N\). The vector \(h(1/f)\) belongs to the
span since \(1/f=(N/f)/N\). Its Fourier coefficient at the inverse
character is nonzero. Up to the size of the kernel of reduction
from \(U\) to \((\Z/f\Z)^\times\), the relevant sum is
\[
 \sum_{a\in(\Z/f\Z)^\times}\chi(a)\fpart{-a/f}
    =-\frac1f\sum_{a=1}^f a\chi(a)=L(0,\chi)\ne0.
\]
Here we used the functional equation and Dirichlet nonvanishing at one
\cite[Ch.~4]{Was}. Taking all odd characters proves the span assertion
over \(\C\), hence over \(\Q\).

The lattice \(\Lat\) is saturated, being defined by integral linear
equalities. Choose a basis \(w_1,\ldots,w_s\) and integers \(n_i>0,a_{ij}\)
with \(n_iw_i=\sum_j a_{ij}e_j\). Take
\(z_i^{n_i}=\prod_j b_j^{a_{ij}}\). Then \(z_i\in\mon_N\cap F\)
by Theorem~\ref{thm:powers}. By \eqref{eq:psi} and evaluation at \(\one\),
\[
                  \Psi(z_i)=z_i\ttt^{w_i}=:T_i.
\]
Indeed the quotient of the two sides has a constant power and value
one at \(\one\). The \(T_i\) are algebraically independent over \(\C\),
hence the \(z_i\) are independent over \(k\). By Lemma~\ref{lem:cm} each
\(b_j\) is a Laurent monomial in the \(z_i\) up to an algebraic factor.
Thus \(K_N\) and \(k(\zz)\) have the same algebraic closure by
\eqref{eq:tel}.

For \(x\in F\cap\alg{K_N}\), \(\Psi(x)\) is algebraic over \(k(T_1,\ldots,T_s)\).
Extend the \(w_i\) to an integral basis of \(\Z^U\). The corresponding
monomial change of variables shows that \(\C(\ttt)\) is purely
transcendental over \(\C(T_1,\ldots,T_s)\). The argument of
Theorem~\ref{thm:pi} applies in several variables, so \(\Psi(x)\in
k(T_1,\ldots,T_s)\). Evaluation at \(\one\) gives \(x\in k(\zz)\).

If \(x\in\Per\), then \(\Psi(x)\) is polynomial in \(\ttt\), hence Laurent
polynomial in the new coordinates. Independence of the extra variables removes their terms.
The remaining coefficients belong to \(k\), since the expression in
\(k(T_1,\ldots,T_s)\) is fixed by every automorphism of \(\C/k\)
acting on Laurent coefficients with the \(T_i\) fixed. Distinct monomials in the \(T_i\) give distinct exponent
vectors in \(\ttt\). Each must be nonnegative. Evaluate at \(\one\)
and apply Theorem~\ref{thm:powers} for the reverse inclusions.
\end{proof}

\newpage
\section{Examples of the intersection rings}\label{app:examples}

For \(N>2\), put \(r=\varphi(N)/2\) and choose one representative
\(u_i\) from each pair in \(U\). Give \(w\in\Lat_+\) degree
\(s=w_u+w_{-u}\). This grading describes the whole intersection ring
by generators and a basis.

\begin{corollary}\label{cor:segre}
Under \textup{(O)}, \(\Per\cap\alg{K_N}\) is isomorphic to
the subalgebra of \(k[X_1,Y_1,\ldots,X_r,Y_r]\) generated by
\[
      \left\{\,\prod_{i=1}^r Z_i:\ Z_i\in\{X_i,Y_i\}\,\right\}.
\]
This is the homogeneous coordinate ring of the Segre embedding of
\((\mathbb P^1)^r\). Its degree-\(s\) part has dimension \((s+1)^r\). In particular the
\(2^r\) displayed generators form a minimal homogeneous generating set.
\end{corollary}

\begin{proof}
In the basis from Appendix~\ref{app:class}, assign to
\(w=\sum_j a_jw_j\) the number \(z^w=\prod_j z_j^{a_j}\).
These numbers multiply by addition of vectors and are linearly
independent by algebraic independence of the \(z_j\). For \(w\in\Lat_+\)
they form a basis of the intersection ring by Theorem~\ref{thm:class}
and the zero-vector case of Lemma~\ref{lem:cm}. Send \(z^w\) to
\(\prod_i X_i^{w_{u_i}}Y_i^{w_{-u_i}}\). For each \(i\) the exponents
sum to \(s\), so the image factors into \(s\) displayed generators.
The \(s+1\) choices in each pair are independent. In degree
one this gives a basis, so none of the displayed generators is redundant.
\end{proof}

\subsection*{Denominator three}
For \(N=3\) the columns for \(A=B(1/3,1/3)\) and \(\pi/A\) are
\((1,0)\) and \((0,1)\). They generate the nonnegative cone over the
integers, so Theorem~\ref{thm:class} gives
\[
              \Per\cap\alg{K_3}=k[A,\pi/A].
\]
Here the generators are algebraically independent. The identity
\(A\,B(2/3,2/3)=2\sqrt{3}\,\pi\) also exhibits the second generator
directly as a period.

\subsection*{Denominator five}
Put \(P=B(1/5,1/5)\), \(Q=B(2/5,1/5)\), with \(U\) ordered as
\(1,2,3,4\). Their vectors are \((1,1,0,0)\) and \((1,0,1,0)\).
Together with \(\pi/P\) and \(\pi/Q\), these give the four choices
of one entry in each of the pairs \((1,4),(2,3)\). Consequently
\[
 \Per\cap\alg{K_5}=k[P,Q,\pi/P,\pi/Q]
      \simeq k[X,Y,Z,W]/(XZ-YW).
\]
Indeed \(XZ-YW\) is irreducible and the image has dimension three by
Theorem~\ref{thm:class}, so its principal ideal is the full kernel.

\subsection*{Arbitrary denominators}
The fields \(K_N\) form a directed system under divisibility. Passing
to their union gives the same classification for the field generated by
all rational Gamma values, since each algebraic equation involves only
finitely many coefficients. For \(N\mid N'\) the order vectors pull back
under the surjection \(U_{N'}\to U_N\), where \(U_n=(\Z/n\Z)^\times\).

Within this class, an ordinary period whose reciprocal is also ordinary
must be algebraic. Indeed the two images under \(\Psi\) are polynomials
with product one, hence constants. By the proof of
Theorem~\ref{thm:class} these constants lie in \(k\). The argument leaves
open the corresponding assertion for periods transcendental over the
full Gamma field.

\newpage
\section*{Relation to earlier work}
Fres\'an and Jossen \cite[Example~1.1.4]{FJ} discuss the expectation
that \(\Gamma(r)\) lies outside \(\Per\) for \(r\in\Q\setminus\Z\).
The beta integral gives the classical upper bound on their degrees
over \(F\), as illustrated in \cite{Lug}. The lower bound here uses
joint systems to allow arbitrary periods in the coefficients.

Long and Le Blanc \cite[\S9.2, Proposition~9.1]{LLS} give a weight
criterion for algebraicity over \(k\), including the rank calculation
used in Appendix~\ref{app:class}. Goel \cite[Theorem~1.2]{Go} studies
the Rohrlich--Lang conjecture and disjointness from mixed Tate periods.
Our questions concern degrees over \(F\) and membership in \(\Per\).
The reciprocal test uses only Sections~\ref{sec:orbit}
and~\ref{sec:pi}. The converse for rational powers in the appendix
also uses the CM realization and absolute Hodge results.

\medskip
\noindent\textit{AI disclosure.}
OpenAI's ChatGPT generated the proposed arguments and drafted this manuscript
in response to the author's questions.

\medskip
\end{document}